\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=25mm,headheight=14pt,headsep=14pt]{geometry}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{xcolor,fancyhdr,tikz}
\usepackage{hyperref}
\definecolor{navy}{HTML}{17354A}
\definecolor{teal}{HTML}{006963}
\definecolor{rust}{HTML}{A23E18}
\definecolor{slate}{HTML}{4F6270}
\definecolor{grid}{HTML}{CED9DE}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={Euclidean Rigidity and Sharp Stability of Convex State Spaces under Finitely Many Filters},
  pdfsubject={Convex state spaces, hyperbolic reflection groups, and stability},
  pdfauthor={Jiankun Su},pdfkeywords={probabilistic theories, reversible filter, Lorentz cone, Coxeter group, rigidity}}
\setlist{leftmargin=1.7em,itemsep=2pt,topsep=4pt,parsep=1pt}
\newtheoremstyle{main}{9pt}{8pt}{\itshape}{}{\color{navy}\bfseries}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathbb B}
\newcommand{\D}{\mathcal D}
\newcommand{\HH}{\mathcal H}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Orth}{\mathrm{O}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\lin}{\operatorname{span}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\cl}{\overline}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\st}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\orderint}{\mathcal I}
\newcommand{\Lor}{\SO^+(1,d)}
\newcommand{\Mmax}{M_{\rm max}}
\newcommand{\ratioend}{r_\infty}
\newcommand{\axes}{D^{\mathrm{ax}}_{d,r}}
\newcommand{\probe}{D^{\mathrm{pr}}_{d,r}}
\newcommand{\one}{\mathbf 1}
\title{Euclidean Rigidity and Sharp Stability of Convex State Spaces under Finitely Many Filters}
\author{Jiankun Su\\Independent Researcher}
\date{17 December 2026}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\color{navy}\bfseries\fontsize{17.1}{21}\selectfont
   Euclidean Rigidity and Sharp Stability of\\
   Convex State Spaces under Finitely Many Filters\par}
  \vspace{11pt}
  {\large Jiankun Su\par}
  \vspace{2pt}
  {\sffamily\small\color{slate}Independent Researcher\par}
  \vspace{6pt}
  {\small 17 December 2026\par}
\end{center}
\vspace{-1pt}
\begin{abstract}
We ask when finitely many positive maps determine the shape of a convex
state space. We fix a spanning frame of opposite preparations and a
finite group of signed permutations. A filter preserves one pair on
success with probability ratio $r>1$ and admits probabilistic recovery
on the whole system. Its transverse singular values are then fixed,
even if the transverse outputs are unknown. In dimension three we
determine the four ratios up to $7+4\sqrt{3}$ at which the rescaled
group can be discrete. The proof extends a gap in the octahedral
distance spectrum using an integer certificate. For an axis-aligned
filter we determine sharp inner and outer radii for every $r$ and
dimension $d\ge 2$. Some discrete groups still force the unit ball.
At fixed parameters where the ball is forced, the worst radial error
for aligned filters is linear in the operator tolerance $\varepsilon$,
except at $(d,r)=(2,17+12\sqrt{2})$ and $(3,7+4\sqrt{3})$. There
the sharp order is $\varepsilon^{2/3}$. A rescaling at a light ray
gives the upper bound, and perturbed convex hulls of integer orbits
give the matching lower bound. The same worst-case order holds at
these two parameters with only two filter outputs calibrated, a full
recovery test and imperfect finite controls. At the three-dimensional
critical ratio, a transverse action bounded away from signed
permutations restores linear stability.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Suppose a device leaves two preparations unchanged whenever it reports
success. One preparation succeeds more often than the other. A second
device can reverse the first, again conditionally on success, on every
input. How much does this tell us about the boundary of the set of
all preparations?

Consider three pairs of states with a common midpoint and linearly
independent differences spanning a three-dimensional state space.
Choose the half-differences as axes. Assume two reversible permutations
of the six states, given in these coordinates by quarter turns about
different axes. A single filter with success ratio $9/4$ forces the
unit ball, and the closure of the rescaled products contains every
spatial rotation. There is no initial assumption of continuous rotational
symmetry. Convex mixing, linear maps over the reals and the topology
used for limits are part of the model.

The two conclusions can separate. Suppose also that the filter
preserves each transverse coordinate line. At $r=7+4\sqrt3$ the
specified operations generate a discrete group after rescaling, yet
the ball is the only possible state space. At $r=16$ their closure
contains every rotation. At a particular algebraic ratio near
$18.14054422$ nonellipsoidal examples exist. At $r=20$ the ball and
the continuous group are again forced. Figure~\ref{fig:radial} gives
the three-dimensional classification for aligned filters.

Without alignment, the problem of discreteness in dimension three
is equivalent to a distance problem for octahedral points of Kleinian
groups. Gehring and Martin \cite{gm} identify the first three distances
and leave a gap up to $1.14$. We prove that the next distance is
exactly $\operatorname{arcosh}2$. A finite polynomial certificate rules
out the intervening interval (Proposition~\ref{prop:gap}).
This distinguishes a sharp threshold for continuous symmetry in the
group closure from a longer interval of ball rigidity.

\st{The stability question}
Even if the ball is unique, the amount by which it can deform under
small errors depends on the ratio. The two exceptional cases in the
abstract occur when the mirrors of a hyperbolic reflection group have
a common ideal vertex. Near the corresponding light ray a product of
length $j$ can turn a radial excess $\delta$ into a time deficit
of order $j^2\delta$. Errors of size $\eps$ can accumulate to order
$j^3\eps$. Taking $j$ of order $\delta^{-1/2}$ suggests the threshold
$\eps\asymp\delta^{3/2}$. To prove sharpness one must also construct
a whole convex body on which every required perturbed map is positive.
Section~\ref{sec:cusp} accomplishes both steps.
Section~\ref{sec:twist} treats the unknown transverse action, for which
the ideal products need no longer be parabolic.

\st{Operational scope}
Finiteness refers to the repertoire of operations. Arbitrarily long
finite products may be used. For a specified successful path approximating
a rotation that no finite word realizes, the success probability goes
to zero (Section~\ref{sec:cost}). A symmetry of the cone and the ability
to implement it deterministically are separate questions.
We study one system of given dimension.

\st{Related work}
Wilce derives Jordan structure under hypotheses including conjugates
and families of reversible filters with arbitrary coefficients
\cite{wilce}. Homogeneity and pure transitivity provide another route
\cite{barnum}. Here the filter data concern states on one marked axis,
and the group is prescribed only on a spanning frame. The assumptions
differ, with no general ordering by strength. Lorentz matrices
are familiar in qubit filtering \cite{vdd}. We derive their form for
an initially unknown cone. Postselected matrix groups and density
criteria also occur in quantum computation \cite{karamchedu}.
Results on composites of balls \cite{km,dl} use additional hypotheses.

The discrete-group arguments draw on classical density and distance
theorems \cite{chen,gm}, the two-elliptic classification of Knapp
\cite{knapp} and Coxeter theory \cite{fu,hofmann}. Maximal and minimal
invariant convex domains and cones have been studied in considerably
greater generality \cite{marquis,dg,mejstrik}. Our quantitative object
is the worst radial error of compatible sections in a fixed preparation
frame when individual generators are perturbed. This differs from
stability of the joint spectral radius \cite{epperlein} and from
estimates based on an approximate parallelogram law \cite{passer}.

The motivation from arithmetic tensor geometry \cite{atg} leads to a
separate application. Using the spectral four-point inequality and
Euclidean realization in \cite{euclid}, Section~\ref{sec:wire} computes
the optimal relative error for four specified preparations.
The rigidity and stability theorems are independent of these tensor
results.

\section{Operational setting and results}
\label{sec:model}
A normalized state is $(1,x)$ with $x$ in a compact convex body
$K\subset\R^d$, $d\ge2$. The positive cone and its weight functional are
\[
 C=\{(t,tx):t\ge0,\ x\in K\},\qquad \ell(t,x)=t.
\]
A branch is a positive linear map $F$ with $\ell F\le\ell$ on $C$.
Its output weight is its success probability on a normalized input.
We divide the output by its weight to condition on success.
A branch is \emph{probabilistically reversible} if a second branch $G$
satisfies
\begin{equation}\label{eq:recovery}
 GF=\gamma I,\qquad \gamma>0 .
\end{equation}
Thus $F^{-1}=G/\gamma$ is positive. All products below are finite before
a closure is taken. Positive scalar factors are removed when we study
groups. The resulting matrices need not preserve weight.

\st{Marked states and controls}
Choose $d$ pairs of states with common midpoint $\mu$ and linearly
independent differences. Use the differences divided by two as coordinate
vectors. With time vector $\mu=(1,0)$ and spatial basis $e_i$, the states
are $p_i^\pm=\mu\pm e_i$. We sometimes identify $e_i$ with its spatial
part. We allow the finite group $\HH_d$ of orientation-preserving
signed permutations of the spatial coordinates for $d\ge3$. For $d=2$
we use all signed permutations. These controls fix $\mu$ and act
reversibly. The group describes a permutation table on the marked states.
The Euclidean norm $|\cdot|$ in these coordinates is an auxiliary norm.
No invariance under a continuous group is imposed.

In particular, $K$ contains the convex hull of $\{\pm e_i\}$, so
$0\in\operatorname{int}K$. We use the standard finite-dimensional
framework for probabilistic theories \cite{mueller}. We do not assume
that any particular binary test is available.

\st{Filter data}
Fix $0<b<a\le1$ and impose
\begin{equation}\label{eq:two}
 Fp_1^+=a p_1^+,\qquad Fp_1^-=b p_1^-,\qquad r=a/b.
\end{equation}
The requirement \eqref{eq:recovery} concerns the whole vector space.
It can be checked on a spanning set. Equation~\eqref{eq:two} specifies
the filter itself on only two inputs. Write $A=F/\sqrt{ab}$ and let
$\Gamma$ be generated by $\HH_d$ and the matrices $A$ of the specified
filters. Write $\B$ for the Euclidean unit ball in $\R^d$ and define
\[
 h=\sqrt r,\quad \eta=\log h,\quad c=\cosh\eta,\quad s=\sinh\eta,
 \quad u=\tanh(\eta/2)=\frac{h-1}{h+1}.
\]
We denote by $B_i(\eta)$ the matrix with block
$\left(\begin{smallmatrix}c&s\\s&c\end{smallmatrix}\right)$ on $(t,x_i)$
and identity elsewhere. These matrices preserve the form
$[v,w]=-v_0w_0+\sum_i v_iw_i$. Its identity component of isometries is
$\Lor$.

\begin{mainthm}[Two specified filter inputs]\label{thm:A}
Under \eqref{eq:recovery} and \eqref{eq:two}, the filter has the form
\[
 A=B_1(\eta)(I_L\oplus O),\qquad
 L=\lin\{\mu,e_1\},\qquad O\in\Orth(d-1).
\]
If $u\le1/\sqrt d$, then $K=\B$. Each of the following hypotheses also
implies $\cl\Gamma\supseteq\Lor$ and $K=\B$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two filters on the same marked pair satisfy
$\log r_1/\log r_2\notin\mathbb Q$.

\item $d=3$ and $1<r\le7+4\sqrt3$, except for
\[
 e^{2\ell_1},\quad e^{2\ell_2},\quad e^{2\ell_3},\quad 7+4\sqrt3 ,
\]
where $\ell_1,\ell_2,\ell_3$ are the three octahedral distances of
\cite[Theorem 7.8]{gm}, approximately $1.05959,1.06128,1.12838$.
\end{enumerate}
For one filter in \textup{(ii)}, a discrete group is possible at
each of the four excluded ratios. At $7+4\sqrt3$ discreteness
is equivalent to $O$ being a signed permutation. The ball is forced
throughout $1<r\le7+4\sqrt3$, including all four ratios.
\end{mainthm}

For example, $4$ and $9$ work as a pair in (i) by unique factorization.
In (ii) each ratio also works alone, regardless of the transverse matrix.
The first three exceptional ratios are about $8.32,8.35,9.55$.
Two quarter turns about distinct coordinate axes generate $\HH_3$.
They permute all axes up to sign, and their squares give the even
sign changes.

\st{The aligned case}
For the exact classification we assume a single filter and impose the
additional condition $Fe_j\in\R e_j$ for $j>1$. We call this filter
\emph{aligned}. The signs are free. Set
\begin{equation}\label{eq:discrete}
 u_m=\sqrt{1-\frac1{2\cos^2(\pi/m)}},\qquad
 \D=\{u_m:m=5,6,\ldots\}\ \cup\ [1/\sqrt2,1).
\end{equation}
The corresponding success ratios are
\begin{equation}\label{eq:ratios}
 c_m=1+2\cos(2\pi/m),\quad r_m=(c_m+\sqrt{c_m^2-1})^2,\quad
 \ratioend=\lim_{m\to\infty} r_m=17+12\sqrt2.
\end{equation}

\begin{mainthm}[Exact classification for one aligned filter]\label{thm:B}
The group $\Gamma$ is discrete precisely when $u\in\D$. Otherwise
$\cl\Gamma\supseteq\Lor$. The least $M\ge1$ giving
$M^{-1}\B\subseteq K\subseteq M\B$ for all compatible bodies is
\begin{equation}\label{eq:sharp}
 \Mmax(d,u)=
 \begin{cases}
 1,&u\notin\D,\\
 \max\{1,\sqrt d\,u\},&u\in\D .
 \end{cases}
\end{equation}
When $\Mmax>1$, both radii are attained, possibly on different bodies,
with the same filter and the same axial tests.
\end{mainthm}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.279cm,y=13.2cm, font=\footnotesize]
  \foreach \y/\lab in {0/1.00,.1/1.10,.20/1.20,.30/1.30}{
    \draw[grid,very thin] (1,\y)--(46,\y);
    \node[anchor=east,text=slate] at (.54,\y) {\lab};
  }
  \foreach \x in {1,8,14,18,24,30,34,40,46}{
    \draw[slate] (\x,-.0035)--(\x,-.0085);
    \node[anchor=north,text=slate] at (\x,-.011) {\x};
  }
  \draw[grid] (1,0)--(1,.30);
  \node[anchor=west,text=navy] at (1,.332) {$M_{\max}(3,u)$};
  \node[anchor=east,text=slate] at (46,-.061) {Success ratio $r$};
  \draw[teal,line width=1.05pt] (1,0)--(33.97056,0);
  \draw[slate,densely dashed,line width=.48pt] (33.97056,0)--(33.97056,.305);
  \node[anchor=south,text=slate] at (33.97056,.308) {$r_\infty$};
  \draw[rust,domain=33.97056:46,samples=50,line width=1.1pt]
      plot(\x,{sqrt(3)*(sqrt(\x)-1)/(sqrt(\x)+1)-1});
  \foreach \x/\y in {18.140544/0.073373,21.266687/0.114738,23.603530/0.140740,25.377002/0.158292,
     26.745988/0.170758,27.820462/0.179960,28.676943/0.186960,29.369371/0.192417,
     29.936368/0.196758,30.406039/0.200271,30.799159/0.203156,31.131315/0.205555,
     31.414367/0.207573,31.657452/0.209286,31.867695/0.210753,32.050715/0.212020,
     32.352107/0.214085,32.776087/0.216946,33.053347/0.218790,33.381509/0.220946,
     33.592732/0.222319,33.746635/0.223311,33.970563/0.224745}{
     \fill[rust] (\x,\y) circle[radius=1.7pt];
  }
  \foreach \x in {8.35241,13.928203}{
    \filldraw[fill=white,draw=navy,line width=.85pt] (\x,0) circle[radius=2.55pt];
  }
  \node[anchor=south,text=navy] at (8.35241,.005) {$r_5$};
  \node[anchor=south,text=navy] at (13.928203,.005) {$r_6$};
  \node[anchor=west,text=rust] at (18.25,.0734) {$r_7$};
  \node[anchor=south east,text=rust] at (21.23,.117) {$r_8$};
  \node[anchor=west,align=left,text=slate] at (2,.213)
      {First nonball example\\$r_7\simeq 18.14054$\\$M_{\max}\simeq 1.07337$};
  \draw[slate,thin] (12.8,.168)--(17.86,.081);
  \node[anchor=west,text=teal] at (18.4,.024) {Ball forced};
\end{tikzpicture}
\caption{The worst compatible radial factor for an aligned filter in dimension three at zero tolerance.
The open circles on the unit line mark discrete groups that still force
a ball. At each isolated upper point the value on the unit line is
replaced by the plotted value. Selected members of the infinite sequence
are shown. The solid upper curve begins at $r_\infty$.}
\label{fig:radial}
\end{figure}

\st{Errors in the maps}
For the perturbation theorem we allow each measured map to deviate from
the model. For each axis and sign, assume the existence of a positive map
$\widetilde A_{i,\pm}$ such that
\begin{equation}\label{eq:tol}
 \|\widetilde A_{i,\pm}-B_i(\pm\eta)E_i\|\le\eps,
 \qquad E_i=\diag(\pm1,\ldots,\pm1),\qquad E_i\mu=\mu,\quad E_ie_i=e_i .
\end{equation}
The norm is the Euclidean operator norm on $\R^{d+1}$. The same $E_i$
is used for the two signs. For an exact aligned filter these matrices
arise by conjugating $A$ and $A^{-1}$ by axis controls. At positive
tolerance the maps need not be exact inverses. They describe success
branches rescaled by specified positive constants.

Define
\[
 M(K)=\min\{M\ge1:M^{-1}\B\subseteq K\subseteq M\B\},
 \qquad \Delta(K)=1-M(K)^{-1}.
\]

Let $\axes(\eps)$ be the supremum of $\Delta(K)$ over bodies containing
the marked frame and admitting the $2d$ positive approximations in
\eqref{eq:tol}. No additional controls are required in this definition.
For instance, one aligned approximation with error $f$ and positive
approximations to every control with error $\tau$ suffice with
$\eps=(h+f)(1+\tau)^2-h$. Conjugate by a control and its inverse,
using separate approximations. Reversing the axis by a diagonal
control leaves the transverse signs unchanged.

\begin{mainthm}[Sharp orders of radial stability]\label{thm:C}
For fixed $d$ and $r>1$, as $\eps\downarrow0$,
\begin{equation}\label{eq:rates}
\axes(\eps)=
\begin{cases}
 \Theta(\eps), & u\notin\D\ \text{or}\ u<1/\sqrt d,\\
 \Theta(\eps^{2/3}), & u\in\D,\ u=1/\sqrt d,\\
 1-1/(\sqrt d\,u)+O(\eps), & u\in\D,\ u>1/\sqrt d .
\end{cases}
\end{equation}
The middle line occurs precisely at $(d,r)=(2,17+12\sqrt2)$ and
$(3,7+4\sqrt3)$. The constants in the first line need not be uniform in $r$.
\end{mainthm}

\st{Partial calibration}
Suppose the controls themselves need only be approximated. For each
$H\in\HH_d$ let there be a positive $\widetilde H$ with
$\|\widetilde H-H\|\le\tau$. In this error model write $F,G$ for
positive maps after rescaling the measured branches by $1/\sqrt{ab}$
and $\sqrt{ab}/\gamma$, respectively. Assume
\begin{equation}\label{eq:pr}
 \|(F-B_1(\eta))|_L\|\le f,\qquad \|GF-I\|\le z,\qquad
 f+z+\tau\le\eps .
\end{equation}
Only two unnormalized filter outputs are calibrated. The recovery
test concerns a spanning family, including transverse inputs.
Let $\probe(\eps)$ be the corresponding supremum of $\Delta(K)$
with the same exact preparation frame.

\begin{mainthm}[Stability with unknown transverse action]\label{thm:D}
For fixed $d,r$ under the partial calibration above,
\[
 \probe(\eps)=
 \begin{cases}
 \Theta(\eps), &u<1/\sqrt d,\\
 \Theta(\eps^{2/3}), &(d,r)=(2,17+12\sqrt2)\ \text{or}\ (3,7+4\sqrt3).
 \end{cases}
\]
The constants are uniform over transverse actions.
\end{mainthm}

The lower bounds permit nonzero recovery error. With exact controls,
exact marked outputs and exact recovery, Theorem~\ref{thm:A} gives
zero deviation in all these cases. Theorem~\ref{thm:D} makes no
rate assertion outside the displayed regimes.

\section{From two specified inputs to continuous symmetries}
\label{sec:normal}

\subsection{What a reversible filter can do off the marked axis}

\begin{lemma}[Normal form]\label{lem:normal}
The first assertion of Theorem~\ref{thm:A} holds. In particular, all
transverse singular values of $F$ equal $\sqrt{ab}$.
\end{lemma}
\begin{proof}
Write $V=\lin\{e_2,\ldots,e_d\}$. By \eqref{eq:two}, $FL=L$ and
$F|_L=\sqrt{ab}\,B_1(\eta)|_L$. To control the other blocks, consider the
order interval
\[
 \orderint=\{v:\mu+v,\ \mu-v\in C\},\qquad
 \Sigma=\int_{\orderint}vv\trans\,\dd v .
\]
It is bounded with interior, so $\Sigma$ is positive definite. Every
cone automorphism $T$ fixing $\mu$ preserves $\orderint$ bijectively.
By volume preservation $|\det T|=1$, whence $T\Sigma T\trans=\Sigma$.
These stabilizers share the inner product with matrix $\Sigma^{-1}$.

Let $H$ be the subgroup of $\HH_d$ fixing $e_1$. On $V$ it has no
fixed vector other than zero, and its invariant symmetric forms are
scalar multiples of the coordinate inner product. For $\dim V=1$ use
the sign change, and for $\dim V=2$ a quarter turn. In larger dimensions
an even sign change kills any chosen off-diagonal entry, and signed
permutations equate the diagonal entries.

The mean of $H$ is the projection $P$ onto $L$ along $V$.
Since $F^{-1}L=L$ and $H$ fixes $L$ pointwise, so does $FHF^{-1}$.
In particular both groups fix $\mu$. Both averages
$P$ and $FPF^{-1}$ are orthogonal projections onto $L$ for the common
inner product. Uniqueness gives $FP=PF$, so $FV=V$.
Let $D=F|_V$. The two stabilizers act orthogonally on $V$ for the
same scalar multiple of the coordinate inner product. Thus
$D\trans D$ is invariant under $H$, giving $D=qO$ with $q>0$ and
$O\in\Orth(d-1)$.

Choose a diagonal control $R$ reversing the first axis.
$(RF)^2/(ab)$ fixes $L$ pointwise and acts on $V$ as an orthogonal
map times $q^2/(ab)$. Its positive and negative powers preserve
$\orderint$. Boundedness forces $q^2=ab$.
\end{proof}

The cube constraint now follows without an assumed test. Positivity
of $A^{\pm n}$ at $(1,x)$ implies $\cosh(n\eta)\pm x_1\sinh(n\eta)>0$.
Taking $n\to\infty$ and permuting the axes yields
\begin{equation}\label{eq:cube}
 \{x:\textstyle\sum_i|x_i|\le1\}\subseteq K\subseteq[-1,1]^d .
\end{equation}

\subsection{An elementary radius test}

Let $C^*$ be the dual cone for the ordinary dot product. Both $C$ and
$C^*$ have compact unit-weight sections with the spatial origin in their
interior. Denote their outer radii by $R$ and $R_*$.
By polarity, with a possible reflection through the origin,
$M(K)=\max(1,R,R_*)$.

\begin{lemma}[One step]\label{lem:one}
Under the hypotheses of Theorem~\ref{thm:A},
$M(K)\le\max(1,\sqrt d\,u)$.
\end{lemma}
\begin{proof}
The normalized filter and its inverse are Lorentz isometries. Conjugating
by the axis controls gives both signs on each axis. Their transposes
are positive on $C^*$ and have the same time rows as the original
matrices, since the transverse orthogonal block commutes with the boost.

Take the larger radius $M>1$ and a point $x$ realizing it in the
corresponding section. Choose $|x_i|\ge M/\sqrt d$ and the sign that
reduces the time component. The image $(t',x')$ of $(1,x)$ satisfies
\[
 0<t'=c-s|x_i|,\qquad |x'|^2=t'^2+M^2-1,\qquad |x'|\le Mt'.
\]
Hence $(M^2-1)(1-t'^2)\le0$ and $t'\ge1$. This gives
$M/\sqrt d\le(c-1)/s=u$.
\end{proof}

\subsection{Why a nondiscrete group suffices}

The following special case of the density alternative of Chen and
Greenberg \cite{chen} admits a short direct proof. In their geometric
formulation the orientation-preserving subgroup contains the squares
of the axial filters. An invariant complete totally geodesic subspace must
contain in its closure the attracting and repelling ends on every
axis, and the axes have no common end.

\begin{lemma}\label{lem:lie}
If $\Gamma$ is nondiscrete, then $\cl\Gamma$ contains $\Lor$.
Consequently $K=\B$.
\end{lemma}
\begin{proof}
Write $\mathfrak g$ for the matrices $Z$ such that $\exp(tZ)$ belongs to
$\cl\Gamma$ for all real $t$. This is a closed linear space, by the product
formula for exponentials, and is invariant under conjugation by $\Gamma$.
It is nonzero. Indeed, choose $Y_j\ne I$ approaching $I$, set
$\delta_j=\|Y_j-I\|$, and pass to a subsequence on which
$(Y_j-I)/\delta_j\to Z$. Then $Y_j^{\lfloor t/\delta_j\rfloor}\to\exp(tZ)$
and $\|Z\|=1$.

Identify the Lie algebra of the Lorentz group with bivectors by
$(a\wedge b)x=[a,x]b-[b,x]a$. Conjugation acts on both factors. For
each axis $i$ let $V_i$ be its spatial complement. The adjoint action of
the filter pointing along that axis preserves the three spaces
\[
 p_i^+\wedge V_i,\qquad p_i^-\wedge V_i,\qquad
 \R(\mu\wedge e_i)\oplus\bigwedge\nolimits^2 V_i .
\]
On each space it is an orthogonal map multiplied, respectively, by
$h,h^{-1},1$. The intersection over $i$ of the third spaces is zero,
as is seen on the coordinate bivectors. Thus some nonzero element of
$\mathfrak g$ has a component in one of the first two spaces for some
axis. Conjugate by the appropriate powers of the filter or its inverse,
divide by $h^n$, and take a converging subsequence of the orthogonal
factors. We obtain a nonzero $p_i^\pm\wedge v$ in $\mathfrak g$.

The orbit of $v$ under the finite stabilizer spans $V_i$. Otherwise the
orthogonal projection onto its span would define a nonscalar invariant
symmetric form. Reversing and permuting the axes now gives all the
bivectors $\mu\wedge e_j$ and $e_j\wedge e_k$. Their exponentials generate
$\Lor$, by the decomposition into a boost and a spatial rotation.
Every invertible limit here preserves $C$ in both directions, by continuity
of inversion and closedness of $C$. Applying Lemma~\ref{lem:one} with
arbitrarily small positive boost lengths gives $K=\B$.
\end{proof}

\subsection{Two strengths and the three-dimensional distance problem}
\label{sec:distance}

For part (i) of Theorem~\ref{thm:A}, consider $A_1^mA_2^{-n}$ on
the same axis. The signed boost length is $m\eta_1-n\eta_2$.
The irrational ratio gives distinct nonzero lengths tending to zero,
by the pigeonhole principle. The transverse factors $O_1^mO_2^{-n}$
have a convergent subsequence. Quotients of consecutive terms of
the subsequence tend to the identity through nonidentity elements.
The transverse factors need not commute. Lemma~\ref{lem:lie} applies.

In dimension three use the hyperboloid
$[v,v]=-1$, $v_0>0$, with origin $o=\mu$ and
$\cosh\dist(v,w)=-[v,w]$. A Kleinian group is a discrete group of
orientation-preserving isometries of this space. Call a point
\emph{octahedral} if its stabilizer is conjugate to
$H=\HH_3$, the rotation group of a cube. Write $G_i(\theta)$ for the
right-handed rotation about $e_i$ fixing $o$.

\begin{lemma}[Realization of a pair]\label{lem:pair}
A discrete single-filter group in dimension three is possible at
length $\eta>0$ if and only if two octahedral points of a Kleinian
group lie at that distance on a common axis of order four.
\end{lemma}
\begin{proof}
If $\Gamma$ is discrete, its orientation-preserving subgroup contains
both $H$ and $AHA^{-1}$ even if $A$ reverses orientation. At $o$ and
$Ao$ these are the full stabilizers, since a discrete point stabilizer
is finite and the octahedral group is maximal among finite rotation
groups in three dimensions. The points share the first fourfold axis,
and $(Ao)_0=c$.

Conversely, place the first point at $o$ with stabilizer $H$ and the
second at $B_1(\eta)o$. Transporting its stabilizer back by the boost
gives a cube group with the same fourfold axis. Its remaining two
fourfold axes form an orthogonal pair in the transverse plane.
The second stabilizer therefore equals $AHA^{-1}$ with
$A=B_1(\eta)G_1(\theta)$ for some $\theta$.

Adjoining $A$ requires a separate argument. Take
$S=\diag(1,-1,1,-1)\in H$. Then $SAS=A^{-1}$, so $AS$ is an
involution interchanging the two stabilizers by conjugation.
It normalizes their discrete join $J=\langle H,AHA^{-1}\rangle$.
Hence $\langle H,A\rangle=J\cup(AS)J$ is discrete.
The ball realizes this group with branches $(a/h)A$ and $h^{-1}A^{-1}$
of weights at most one and composition $(a/r)I$.
\end{proof}

We specify which parts of the distance results we use. On a common
fourfold axis, Gehring and Martin \cite[Theorem 7.8]{gm} give three
lengths $\ell_1,\ell_2,\ell_3$ with realizing groups, followed by
a lower bound of $1.14$. We use only the weaker separation $>1.13$
after these three. The symbols $\ell_j$ denote the actual lengths,
never the printed decimals. This theorem and Lemma~\ref{lem:pair}
already settle $1<r\le8$ and $r=9$.

\st{An endpoint and a distinction between axes}
Put $d_0=\operatorname{arcosh}2$. On an axis of order three the least
distance is $d_0$. To identify the first entry of
\cite[Theorem 7.11]{gm} exactly, put $\one=(1,1,1)\trans$ and take
\[
 T=\begin{pmatrix}2&\one\trans\\ \one&\one\one\trans-I_3\end{pmatrix}.
\]
On the plane spanned by $o$ and the unit spatial diagonal it is a
boost with $c=2$, and it is $-I$ on the orthogonal complement.
The group $\langle H,T\rangle$ is discrete by integrality.
The points $o,To$ are octahedral and share the diagonal threefold
axis, fixed by the cyclic permutation. Their distance is $d_0<1.32$,
so it must be the first entry, the other possibilities exceeding
$1.56$. There is no fourfold axis on this diagonal in $H$.

Thus the common-axis assertion in the summary
\cite[Theorem 9.1(2)]{gm}, read literally for all distances below
$1.6140$, would exclude this example. We use the individual
Theorems 7.8, 7.11, 7.14 and 8.10 of \cite{gm} instead. The last
two exclude a common axis of order two or no common axis at distances
below $d_0$. Consequently any two distinct octahedral points closer
than $d_0$ share a fourfold axis and are more than $1.05$ apart.

The approximate value $1.31696$ already occurs for orders three and four
in \cite[Theorem 5.1 and Table 5.4]{gm}, under an additional hypothesis
that another pair of axes meet, possibly at infinity. The point of the
next argument is to exclude intervening distances on a fourfold axis
without that extra hypothesis.

\begin{prop}[Gap after the third octahedral distance]\label{prop:gap}
The possible positive distances between octahedral points of Kleinian
groups up to and including $d_0$ are exactly
$\ell_1,\ell_2,\ell_3,d_0$. Each of the four occurs on a fourfold axis, and $d_0$ also occurs
on a threefold axis.
\end{prop}
\begin{proof}
Suppose $\ell_3<\eta<d_0$ occurs. By the preceding discussion
and Lemma~\ref{lem:pair}, we may work in the discrete group
$\langle H,A\rangle$ with $A=B_1(\eta)G_1(\theta)$. Multiplication
by quarter turns and reflection of the coordinate system reduce to
$0\le\theta\le\pi/4$. Reflection in a coordinate plane containing the
axis normalizes $H$ and changes the sign of the twist.

No orbit point $Wo$ can have $1<(Wo)_0<c$. Indeed its distance
$d'$ from $o$ would satisfy $1.05<d'<\eta<d_0$. It would therefore
lie on one of the six coordinate rays. On that ray some point of
the orbit $H(Ao)$ is at distance $\eta$ from $o$. The two distinct
octahedral points would be separated by less than $0.27$, contradicting
the same lower bound.

But $c>\cosh(1.13)>1.709$ and
$q=\tan(\theta/2)\in[0,\sqrt2-1]\subset[0,0.415]$.
The integer certificate in Appendix~\ref{sec:certificate} gives
a word $W$ with $1<(Wo)_0<c$ throughout this rectangle for $c<2$.
Each letter is a cyclic conjugate of $A$ or its inverse.
This contradiction proves the gap. For the fourfold endpoint take
the untwisted boost at $c=2$. In coordinates $(t,\sqrt3 x)$ its
axial block is $\left(\begin{smallmatrix}2&1\\3&2\end{smallmatrix}\right)$
and the controls remain integral. Hence this group is discrete too.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:A}]
Combine Lemmas~\ref{lem:normal}--\ref{lem:lie}, the argument for (i),
Lemma~\ref{lem:pair} and Proposition~\ref{prop:gap}.
Since $u\le1/\sqrt3$ is equivalent to $r\le7+4\sqrt3$, the radius
bound covers all four exceptions.

At $c=2$ the certificate still applies for $q>0$. Thus in a discrete
group the two cube frames coincide after transport by $B_1(-\eta)$,
up to a quarter turn. In terms of the original matrix, the transported
second stabilizer is the conjugate of $H$ by $I_L\oplus O$. Hence
this orthogonal map normalizes $H$ and permutes its fourfold axes,
so $O$ is a signed permutation, even if it reverses orientation.
Conversely any such matrix belongs after the boost to the discrete
enlargement $W$ at $u_6$ in Section~\ref{sec:class}.

In particular $e^{2\ell_1}$ is
the sharp endpoint of the \emph{open} interval starting at $1$
on which every twist forces a nondiscrete group.
\end{proof}

\subsection{The cost of a prescribed successful path}
\label{sec:cost}

With finitely many exact filters and their specified recoveries,
put $\chi=\max\{\sqrt{ab},\gamma/\sqrt{ab}\}$ over all pairs.
As $G p_1^-=(\gamma/b)p_1^-$, one has $\gamma\le b$ and $\chi<1$.
Suppose rescaled words converge to a rotation that no finite word
realizes. Their numbers $m$ of filter and recovery letters tend to
infinity, because the other controls form a finite group.
On any normalized input the probability of that prescribed history
is at most $(1+o(1))\chi^m$, uniformly by compactness.
This is a statement about a single successful path, with no bound
on protocols combining several histories.

The full recovery assumption is significant. On the cross-polytope
in \eqref{eq:cube}, project onto $L$ along the other coordinates
before applying each of the branches $(a/h)B_1$ and $h^{-1}B_1^{-1}$.
The axis interval is invariant under the projective boosts, so both
branches are positive. The two marked outputs are exact and the
composition is $a/r$ times the projection. Recovery on the two
axis states by itself would therefore admit a nonball.

\begin{example}[A quantum realization]
Identify $(t,x)$ with $(tI+\sum_i x_i\sigma_i)/2$ using the three Pauli
matrices, taking the first axis to be the diagonal one. The branches
$\rho\mapsto D\rho D^\dagger$ and $\rho\mapsto D'\rho D'^\dagger$ with
$D=\diag(1,2/3)$ and $D'=\diag(2/3,1)$ compose to $(4/9)\rho$.
They realize the stated $9/4$ ratio with the required finite rotations.
\end{example}

Here $d$ is the affine dimension of the state space. For complex
systems with at least three levels, the segment between orthogonal
pure states lies on the boundary of the density-matrix body, ruling
out a Euclidean ball. A qutrit ($d=8$) already fails the control
hypothesis. The group $\HH_8$ contains central inversion. Its center
would have to be the centroid $I/3$ by unitary invariance, but
$2I/3-P$ has a negative eigenvalue for every rank-one projector $P$.

\section{The classification for an aligned filter}
\label{sec:class}

\subsection{A finite enlargement and a triangle}
Let $H$ denote all signed spatial permutations, including reflections.
Define $W=\langle H,B_i(\eta):1\le i\le d\rangle$. The aligned
normal form gives $\Gamma\subseteq W$. For each $i$ the group
$\Gamma$ contains $A_{i,\pm}=B_i(\pm\eta)E_i$ with $E_i$ a diagonal
transverse sign. A signed permutation conjugates a boost to an axial
boost of either sign. Moving all signs and permutations to the right,
one letter at a time, gives
\begin{equation}\label{eq:finiteindex}
 W=\Gamma H,\qquad [W:\Gamma]\le 2^d d! .
\end{equation}
The same finite-index conclusion holds for the group generated by the
$A_{i,\pm}$ alone. The auxiliary reflections in $H$ need not preserve
the unknown cone. If $W$ is nondiscrete, take distinct elements
converging to the identity in one right coset and form pairwise
quotients to get nondiscreteness in the original group.

Let $J_i$ reverse coordinate $i$. The reflection
$P_i=B_i(\eta)J_i$ fixes the hyperplane $x_i=ut$. Use the hyperboloid
$[v,v]=-1$, $t>0$, and its Klein coordinates $y=x/t$. In a coordinate
plane $W$ contains the group generated by mirrors
$y_2=0$, $y_2=y_1$ and $y_1=u$. If $0<u<1/\sqrt2$ the chamber candidate
$0\le y_2\le y_1\le u$ is a compact triangle. Its angles are
\begin{equation}\label{eq:angle}
 \pi/2,\qquad \pi/4,\qquad
 \alpha=\arccos\!\left(\frac1{\sqrt{2(1-u^2)}}\right)\in(0,\pi/4).
\end{equation}
The outward unit normals of the last two mirrors have inner product $-1/\sqrt{2(1-u^2)}$.

The next criterion is also a special case of Knapp's classification
\cite[Theorem 2.3]{knapp}. The orientation-preserving subgroup is
generated by elliptics of orders two and four with product trace of
absolute value $2\cos\alpha$. In the compact case the exceptional
alternatives with equal orders, an odd order paired with two, or an
order three do not apply. We include an area argument so the exclusion
does not require the classification. For general decompositions see
\cite{felikson}.

\begin{lemma}[Excluding multiple angles]\label{lem:area}
If this triangle generates a discrete reflection group, then
$\alpha=\pi/m$ for an integer $m\ge5$.
\end{lemma}
\begin{proof}
If $\alpha/\pi$ is irrational the product of the two adjacent
reflections is an infinite-order rotation about an interior point, which
rules out discreteness. Suppose $\alpha=k\pi/n$ in lowest terms with
$k\ge2$. In a discrete group only finitely many mirrors can meet the
compact triangle, since each such reflection fixes a point in the
triangle and the action is proper. They divide it into convex chambers.
The angles of a chamber are $\pi/j$ with $j\ge2$, by the finite
dihedral stabilizer at an intersection of mirrors.

At the vertex of angle $k\pi/n$, the original pair of mirrors generates
mirrors spaced by $\pi/n$. At least $k$ chambers meet there, each with
one angle at most $\pi/n$. A triangular chamber has area at least
$\pi/6-\pi/n$, since the other two angles sum to at most
$\pi/2+\pi/3$. A chamber with four or more sides has area at least
$\pi/2-\pi/n$ by the hyperbolic polygon area formula. Summing over the
incident chambers gives
\[
 \pi/4-k\pi/n\ \ge\ k(\pi/6-\pi/n),
\]
which would require $k\le3/2$.
\end{proof}

Equations~\eqref{eq:angle} and~\eqref{eq:discrete} now imply
nondiscreteness if $u\notin\D$. Lemma~\ref{lem:lie} gives the asserted
closure and the unit ball.

\subsection{The discrete parameters}

For $u\in\D$ define the unit spacelike vectors
\begin{equation}\label{eq:roots}
 \alpha_0=\frac{u\mu+e_1}{\sqrt{1-u^2}},\qquad
 \alpha_i=\frac{e_{i+1}-e_i}{\sqrt2}\quad(1\le i<d),\qquad
 \alpha_d=-e_d .
\end{equation}
The reflections $\rho_i v=v-2[v,\alpha_i]\alpha_i$ generate $W$.
They are $P_1$, the adjacent transpositions and the final sign reversal.
Nonadjacent inner products vanish. The successive ones are
\[
 -\frac1{\sqrt{2(1-u^2)}},\quad
 \underbrace{-\tfrac12,\ldots,-\tfrac12}_{d-2},\quad
 -\frac1{\sqrt2}.
\]
The first is $-\cos(\pi/m)$ at $u_m$ and at most $-1$ for
$u\ge1/\sqrt2$. The vectors form a basis. Thus the Coxeter root
criterion applies, including the case of a product less than $-1$
\cite[Definition 1.1, Proposition 1.3 and Corollary 1.4]{fu}.
For each reduced word $w=\rho_{i_1}\cdots\rho_{i_l}$ it gives
\begin{equation}\label{eq:positive}
 \rho_{i_1}\cdots\rho_{i_{j-1}}\alpha_{i_j}
   \in\sum_{k=0}^d\R_{\ge0}\alpha_k\qquad(1\le j\le l).
\end{equation}
In particular a nonidentity $w$ sends the last simple root in a reduced
word to the negative root cone. Each of the finitely many simple roots
has positive distance from that closed cone. This separates the identity
from the rest of $W$, proving discreteness.

\subsection{Sharp examples on both sides of the ball}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:B}]
Lemma~\ref{lem:one} settles the remaining cases except for sharpness
when $u\in\D$ and $Q=\sqrt d\,u>1$. Set
\[
 p=\mu+u\sum_{i=1}^d e_i,\qquad [p,p]=Q^2-1>0 .
\]
This is a spacelike vector. The essential point is that every image of
$p$ under $W$ has positive time component. In fact $[p,\alpha_i]=0$
for $i<d$ and $[p,\alpha_d]=-u$. Telescoping a reduced word gives
\[
 wp-p=\sum_{j=1}^l -2[p,\alpha_{i_j}]\,
           \rho_{i_1}\cdots\rho_{i_{j-1}}\alpha_{i_j}.
\]
All the coefficients are nonnegative. Each simple root has nonnegative
time component, so \eqref{eq:positive} yields $(wp)_0\ge1$.

Let $K_+$ be the closed convex hull of the spatial coordinates of $wp$
divided by $(wp)_0$, for $w\in W$. For every orbit point,
\[
 \left|\frac{(wp)_{\rm sp}}{(wp)_0}\right|^2
     =1+\frac{Q^2-1}{(wp)_0^2}\le Q^2 .
\]
Equality holds at $p$. No normalized orbit point has $|x_i|>1$,
since a sufficiently large inverse boost would give negative time.
Hence $K_+$ lies in the cube. Each boost has time factor at least
$c-s=1/h$ there. Projective normalization reweights convex combinations
by positive factors, so the whole closed hull is invariant in both
directions. Averaging signs gives the center. Repeated boosts of this
center approach all marked states.

This construction is the normalized section of the closed Tits cone.
Indeed the fundamental chamber at $t=1$ is
$u\ge x_1\ge\cdots\ge x_d\ge0$.
Its vertices are sign averages of $p$, so $K_+$ contains this chamber
and all its translates. Conversely $p$ belongs to the chamber and
the Tits cone is convex. The condition $(wp)_0\ge1$ is also an instance
of the orbit inclusion of Hofmann and Neeb \cite[Theorem 2.5]{hofmann}.
The direct argument keeps track of the Euclidean radius.

Set $K_-=K_+^\circ=\{z:z\cdot x\le1\text{ for all }x\in K_+\}$.
Sign symmetry identifies it with the section of the dual cone.
The boost matrices are symmetric, and transposes of signed permutations
are again signed permutations. Thus $K_-$ works with the same operations.
Its inradius is $1/Q$, attained along the diagonal. Both bodies lie in
the cube and contain the axial states. Their signed permutation symmetry
would make any ellipsoid a ball of radius one, so neither is an ellipsoid.

For either body take $F=(a/h)B_1(\eta)E_1$ and
$G=h^{-1} B_1(-\eta)E_1$. Their weights are at most one on the cube,
$GF=(a/r)I$, and the first-axis success probabilities are $a$ and $a/r$.
A failure branch can prepare $\mu$ with the remaining weight. This gives
the claimed operational examples.
\end{proof}

\begin{example}[First loss of ball rigidity in three dimensions]\label{ex:seven}
Here $u_5<1/\sqrt3=u_6<u_7$. The first nonball parameter is $r_7$.
Indeed $c_7$ is the unique root of $c^3-2c^2-c+1=0$ in $(2,3)$.
Bracketing it by rational endpoints gives
\[
 18.14054422028<r_7<18.14054422029,\qquad
 1.07337264255<\sqrt3\,u_7<1.07337264256.
\]
The largest possible value of $(x_1+x_2+x_3)/\sqrt3$ on $K_+,\B,K_-$
is respectively $\sqrt3\,u_7$, $1$ and $1/(\sqrt3\,u_7)$.
If the axial tests are available, these quantities can be estimated
on separately prepared copies.
\end{example}

\section{Radial stability under perturbations}
\label{sec:stable}

We first prove a bound that uses only one application of a filter. Then
we show how a finite set of products improves it. For upper bounds
we use only positivity, the compact sections of $C$ and $C^*$, and the
stated matrix error. As in Lemma~\ref{lem:one}, the dual argument is
essential to control inward deviations.

\subsection{A quantitative radius test}

Let $M=M(K)>1$ and choose a point $Mn$ with $|n|=1$ in the section
attaining this radius, using either $C$ or $C^*$. Let $L_0$ be a
time-oriented Lorentz isometry with a positive approximation on that cone
of operator error at most $e$. Write
$L_0(1,Mn)=(\tau,z)$. Then
\begin{equation}\label{eq:radial}
 \sqrt{\tau^2+M^2-1}-M\tau=|z|-M\tau\le e(1+M^2).
\end{equation}
Indeed, the approximate image satisfies the same inequality with zero
right side in the expression $|z|-M\tau$. The Lipschitz constant of that
expression and the norm of the input both equal $\sqrt{1+M^2}$.
At $\tau=1$ the left side of \eqref{eq:radial} vanishes. For $\tau\le1$
its derivative is at most $1/M-M$. Thus, for any $\lambda\ge0$,
\begin{equation}\label{eq:certificate}
 1-\tau\ge M\lambda
 \quad\Longrightarrow\quad
 e\ge\lambda\frac{M^2-1}{M^2+1}\ge\lambda\Delta(K).
\end{equation}
This remains true for negative $\tau$.

\begin{prop}[One-step bound]\label{prop:bound}
Set $k=s/\sqrt d$ and $\beta=\sqrt d\,u$. Under \eqref{eq:tol},
\begin{equation}\label{eq:quad}
 k\Delta(1-\beta+\beta\Delta)\le\eps,\qquad
 \Delta\le
 \frac{\sqrt{(1-\beta)^2+4\beta\eps/k}-(1-\beta)}{2\beta}.
\end{equation}
The bound also holds if the transverse signs in \eqref{eq:tol} are
replaced by arbitrary orthogonal blocks.
\end{prop}
\begin{proof}
Choose $m=\max_i|n_i|$ and the opposing boost, with time component
$\tau=c-sMm$. The time row is unchanged by transposition since the
transverse block fixes the boosted plane. By \eqref{eq:certificate},
\begin{equation}\label{eq:strong}
 \eps\ge s\Delta(m-u/M)_+ ,
\end{equation}
where $x_+=\max(x,0)$. Now use $m\ge1/\sqrt d$ and $M^{-1}=1-\Delta$.
\end{proof}

If $\beta<1$, this gives $\Delta\le\eps/(1-c+s/\sqrt d)$. For fixed
matrix tolerance the denominator is largest at
$\tanh\eta=1/\sqrt d$, or $r=(\sqrt d+1)/(\sqrt d-1)$. This optimizes
the displayed certificate. It does not account for sampling costs.
If $\beta>1$, the upper bound is $1-1/\beta+O(\eps)$. For discrete
parameters with $\beta>1$, the exact examples in
Theorem~\ref{thm:B} already attain its constant term.

\subsection{A finite set of products}

Suppose that for each unit $n$ some ideal word of length at most $l$
has time row $(a,b\trans)$ satisfying
\begin{equation}\label{eq:cover}
 a+b\cdot n\le1-\lambda,\qquad \lambda>0 .
\end{equation}
Since $a\ge1$, its time component at $(1,Mn)$ is at most $1-M\lambda$.
The operator error of a product is at most $(h+\eps)^l-h^l$ by
telescoping, since the ideal matrices have norm $h$. For the dual cone
one uses the corresponding transposed letters in the same order. The
aligned ideal letters are symmetric. Equation~\eqref{eq:certificate}
yields
\begin{equation}\label{eq:word}
 \Delta\le\big((h+\eps)^l-h^l\big)/\lambda.
\end{equation}

For $u\notin\D$, \eqref{eq:cover} follows even if the $E_i$ in
\eqref{eq:tol} were chosen independently. To see this, enlarge the
ideal alphabet by the finite signed permutations. Equation
\eqref{eq:finiteindex} still holds. The enlarged group has closure
containing $\Lor$ by the proof of Theorem~\ref{thm:B} applied to
pure boosts. A closed finite-index subgroup contains the identity
component, since its finitely many cosets are closed and open. Hence the
closure of the ideal alphabet alone contains $\Lor$. Here inverses
are already letters. A boost directed against $n$ sends $(1,n)$ to
time less than one. A sufficiently accurate word retains a strict
margin in a neighborhood of $n$. Compactness of the sphere gives a
finite subcover. For fixed $d$ there are finitely many sign choices, so
the estimate is uniform over them.

\begin{example}[A six-step certificate at $r=16$]\label{ex:six}
In dimension three $\beta>1$ at this ratio. Nevertheless the following
word has a useful time row. Write $B_i^\pm=B_i(\pm\log4)$. The first row
of $B_1^+B_2^+B_1^-B_2^-B_1^+B_2^+$ is
\[
 \frac1{262144}(327169,\ 181560,\ -73185,\ 0).
\]
Permute and orient the two axes to oppose the two largest absolute
coordinates of $n$. Transverse signs can be moved all the way to the
left by choosing the signs of subsequent boosts appropriately. A left
spatial sign does not change the time row. If $b_1,b_2$ denote the two
nonzero absolute spatial coefficients in decreasing order, their dot
product with the two largest absolute coordinates is at least
\[
 \min\{b_1,\ (b_1+b_2)/\sqrt2,\ (b_1+b_2)/\sqrt3\}.
\]
Write the sorted vector as a nonnegative combination of $(1,0,0)$,
$(1,1,0)$ and $(1,1,1)$ and apply the triangle inequality. The row therefore gives $\lambda=3/10$ in
\eqref{eq:cover}. If an error bound for the full six-step branch is
available, it can replace the numerator of \eqref{eq:word}.
\end{example}

The constant in the linear rate cannot be uniform near $r_7$ in
dimension three. Away from the isolated ratios take $r\to r_7$ and
use the body and exact letters at $r_7$ as approximants. Their error
is $|\sqrt r-\sqrt{r_7}|$ because the two boost eigenvalues are
$h,h^{-1}$. The deviation stays at least $1-1/(\sqrt3\,u_7)>0$.

\subsection{A lower bound for the linear regime}

Let $K_z$ be the convex hull of $\B$ and all signed diagonal points
$(1+z)(\pm1,\ldots,\pm1)/\sqrt d$ for small $z>0$. Before each ideal
boost, multiply the transverse coordinates by
\[
 b_z=\sqrt{\frac{(1+z)^{-2}-1/d}{1-1/d}} .
\]
This sends the entire body into $\B$, which the subsequent boost
preserves projectively. The axial states and their success probabilities
are unaffected. The matrix error is exactly $1-b_z=\Theta(z)$ and
$\Delta(K_z)=z/(1+z)$. Taking $z$ proportional to $\eps$ proves the
linear lower bound in Theorem~\ref{thm:C}. All these positive maps
can be rescaled to branches by dividing by $h$, since $K_z$ lies in
the coordinate cube.

\section{The two critical parameters}
\label{sec:cusp}

It remains to consider $u\in\D$ and $\sqrt d\,u=1$.
Since $1/\sqrt5<u_5<1/2<u_6=1/\sqrt3$ and $u_m$ increases to
$1/\sqrt2$, this occurs only for $d=2,3$. The values of $(c,s)$
are $(3,2\sqrt2)$ and $(2,\sqrt3)$ respectively. The one-step bound
gives $O(\sqrt\eps)$. A parabolic product of reflections gives the
stronger exponent $2/3$. Near a diagonal, a radial error $\delta$ causes
a drop of order $j^2\delta$ in the time coordinate after $j$ blocks,
while map errors can accumulate to order $\eps j^3$. The drop becomes
macroscopic at $j$ of order $\delta^{-1/2}$. For positivity to survive,
$\eps\delta^{-3/2}$ must then be bounded away from zero. We make this
argument precise and construct a matching family.

\subsection{Upper bound from a parabolic product}

\begin{prop}\label{prop:cuspupper}
At either critical parameter, $\Delta(K)\le(4096\eps)^{2/3}$.
\end{prop}
\begin{proof}
Put $\delta=\Delta(K)>0$. Assume $\eps<1/4096$, since otherwise the
claim is automatic. By \eqref{eq:quad}, $\delta\le\sqrt\eps<1/16$.
Choose the extremal section as before and rescale its vector to
$v=(1-\delta,n)$. Relabel signs so $n_i\ge0$. Write
$a=(1,\ldots,1)/\sqrt d$, $m=\max_i n_i$. If
\[
 m-1/\sqrt d\ge\frac{\sqrt\delta}{3(d-1)\sqrt d},
\]
then \eqref{eq:strong} gives $\eps\ge\delta^{3/2}/6$.
Otherwise $|n-a|\le\sqrt\delta$. In fact, if every excess over
$1/\sqrt d$ is at most $b\le1/\sqrt d$, each coordinate deficit is
at most $3(d-1)b$ by summing the other squared excesses
$n_j^2-1/d$ and using $n_i+1/\sqrt d\ge1/\sqrt d$.
Consequently
\begin{equation}\label{eq:offset}
 y=a\cdot n-(1-\delta)=\delta-|n-a|^2/2\ge\delta/2 .
\end{equation}

Use $P_i=B_i(\eta)J_i$ as above. Take $T=P_1P_2$ for $d=2$ and
$T=P_1P_2P_1P_3$ for $d=3$. In coordinates $(t,z)$ with
$z=\sqrt d\,x$ their matrices are, respectively,
\[
 \begin{pmatrix}9&-2&-6\\12&-3&-8\\4&0&-3\end{pmatrix},
 \qquad
 \begin{pmatrix}10&-2&-2&-5\\12&-2&-3&-6\\12&-3&-2&-6\\3&0&0&-2\end{pmatrix}.
\]
In both cases $N=T-I$ satisfies $N^3=0$. In these scaled coordinates
the time row of $N^2$ is $2q_d(1,-1/d,\ldots,-1/d)$ with $q_2=8$,
$q_3=9$. Expanding $T^j=I+jN+\binom j2N^2$ for positive and negative
integers and returning to the original coordinates gives
\begin{equation}\label{eq:para}
 \frac{(T^jv)_0+(T^{-j}v)_0}{2}=1-\delta-q_d j^2 y,\qquad
 (T^{\pm j})_{00}=1+q_d j^2 ,
 \quad q_2=8,\quad q_3=9 .
\end{equation}
Choose $U=T$ or $T^{-1}$ so that the linear term in the time component
is nonpositive. Ideal time decreases to $-1$ or below by step
$n_0\le\lceil1/\sqrt{2\delta}\rceil\le1/\sqrt\delta$, by
\eqref{eq:offset} and \eqref{eq:para}. Take $n_0$ to be the first
such step.

\st{Accounting for the auxiliary signs}
The $P_i$ need not be available maps. Given a diagonal spatial sign $S$,
choose the next sign $S'=J_i S E_i$ and boost sign $-S_{ii}$ so
that $S' A_{i,\pm} S^{-1}=P_i$. This follows by moving the diagonal signs
through the boost. The initial $S$ includes the sign relabeling of $n$.
Use the same choices for the measured maps, or their transposes on
the dual. Consecutive signs cancel. Each transformed prefix differs
from a true positive output by only a final spatial sign. It has
nonnegative time, and spatial length at most $M$ times its time.
The per-letter error in these coordinates is still at most $\eps$.

\st{Controlling error over repeated blocks}
In the original Euclidean norm each perturbed block is $U+D_j$
with $\|D_j\|\le256\eps$. Indeed, the bounds are
$2(h+\eps)\eps$ for $d=2$ and $4(h+\eps)^3\eps$ for $d=3$.
Let $v_j$ be the adjusted perturbed output after $j$ blocks, $v_0=v$.
Then
\[
 v_k-U^k v=\sum_{j=0}^{k-1}U^{k-1-j}D_jv_j.
\]
The time row of $U^i$ has Euclidean length
$\sqrt{2(1+q_d i^2)^2-1}$ by Lorentz invariance. The sum of these
lengths from $i=0$ to $k-1$ is at most $3\sqrt2\,k^3$, by summing
$\sqrt2(1+9i^2)$.

Suppose $\delta^{3/2}>4096\eps$. As long as earlier perturbed times
are at most two, the corresponding $|v_j|\le 2\sqrt{1+M^2}<3$ since
$M\le16/15$. The error in time at each $k\le n_0$ is then bounded by
\[
 3\sqrt2\,k^3\cdot256\eps\cdot3
 <4096\eps\delta^{-3/2}<1 .
\]
The ideal times are at most one, so induction keeps the perturbed times
below two. At $n_0$ the perturbed time is negative, a contradiction.
\end{proof}

\subsection{A matching family of perturbed cones}

\begin{prop}\label{prop:cusplower}
At either critical parameter and for $0<\xi\le10^{-4}$ there is a
compatible body of outer radius $1+\xi$ containing $\B$. The error in
\eqref{eq:tol} is at most $C_d\xi^{3/2}$ with $C_2=1280$ and $C_3=384$.
The filter preserves the two marked axial states on success.
\end{prop}
\begin{proof}
Put $a=(1,\ldots,1)/\sqrt d$. Start at $(1,a)$ on the light cone and take its orbit under signed
permutations and all ideal axial boosts. Write an orbit vector as
$(t,tn)$ with $|n|=1$. In the scaled coordinates $z=\sqrt d\,tn$
all entries initially equal one. A single boost acts by
\[
 (t',z_i')=
 \begin{cases}
 (3t\pm2z_i,\ 3z_i\pm4t),&d=2,\\
 (2t\pm z_i,\ 2z_i\pm3t),&d=3 .
 \end{cases}
\]
All entries remain odd integers and $t>0$, so $t\ge1$.
For any axis $i$ the length transverse to it obeys
\begin{equation}\label{eq:parity}
 |n_\perp|\ge\sqrt{(d-1)/d}\,/t .
\end{equation}
Take $K_\xi$ to be the closed convex hull of $\B$ and the points
\begin{equation}\label{eq:spikes}
  (1+\xi/t^2)n
\end{equation}
for the whole orbit. Its outer radius is $1+\xi$.
Since $1-|n_i|\ge(d-1)/(2dt^2)$ it lies in the cube.
It has all signed permutation symmetries.

After each boost multiply the transverse coordinates by $1-\rho$,
where $\rho=C_d\xi^{3/2}$. This leaves the time row and the axial
coordinate unchanged. The matrix error is exactly $\rho$, since an
ideal boost is the identity on transverse coordinates. The two
opposite maps compose to the identity on the axial plane and multiplication
by $(1-\rho)^2$ on its complement. Their relative recovery error
is $2\rho-\rho^2$.

We prove positivity on the entire cone. The ball maps into the ball.
Fix a boost $B$ and write
\[
 B(1,n)=(q,qn'),\qquad B(1,0)=(c,w),\qquad
 h^{-1}\le q\le h,\qquad |w|=s .
\]
Set $t'=qt\ge1$, $e=\xi/t'^2$, $\lambda=\xi/t^2=q^2e$. For the
enlarged direction \eqref{eq:spikes} the ideal time is
$Q=q+\lambda(q-c)\ge q/2$, since $\lambda\le10^{-4}$ and $hs<18$.
The normalized spatial image is
\[
 x=n'+\frac{\lambda}{Q}(cn'-w).
\]
The identity $c-w\cdot n'=1/q$ follows from preservation of the
Lorentz product. With $D=2hs$ we get
\begin{align}
 |x-n'|&\le 2h^2e,\notag\\
 |n'\cdot x-(1+e)|&=e|q/Q-1|\le De^2,\label{eq:three}\\
 |x-(n'\cdot x)n'|&\le De.\notag
\end{align}

If the damped point $x-\rho x_\perp$ were outside $K_\xi$, a unit
vector $b$ would strictly separate it. Here $\perp$ denotes the
component transverse to the instrument axis. By symmetry under transverse
sign reversal we may assume $b_\perp\cdot x_\perp\ge0$. Then
$b\cdot x>1$, so $|b-n'|\le2h\sqrt e$ by the first bound in
\eqref{eq:three}. The point $(1+e)n'$ belongs to $K_\xi$.
Resolving along and orthogonally to $n'$ gives
\[
 b\cdot x-(1+e)b\cdot n'
 \le D(e^2+2h e^{3/2})\le D(1+2h)e^{3/2}.
\]
On the other hand $L=|n'_\perp|\ge1/(\sqrt2\,t')$ by \eqref{eq:parity}.
Since $128h^2\xi\le1$, we have $|b-n'|\le2h\sqrt e\le L/4$.
Crucially, $w$ is axial. Thus $x_\perp=(1+c\lambda/Q)n'_\perp$ and
\[
 b_\perp\cdot x_\perp\ \ge\ \tfrac34 L^2\ \ge\ \frac{3}{8t'^2}.
\]
We have $3C_d/8\ge D(1+2h)$, using $h<6,s<3$ in dimension two
and $h<4,s<2$ in dimension three. As $t'\ge1$, the
loss $\rho\,b_\perp\cdot x_\perp$ cancels at least the entire possible
excess. This contradicts strict separation. Positive time and convexity
extend the claim to the closed hull. Rescaling by $1/h$ gives actual
success branches, as in the proof of Theorem~\ref{thm:B}.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:C}]
At either exceptional point take $\xi=(\eps/C_d)^{2/3}$ for small
$\eps$. Proposition~\ref{prop:cusplower} gives
$\Delta(K_\xi)=\xi/(1+\xi)\ge\xi/2$.
Together with Proposition~\ref{prop:cuspupper} this proves the middle
line of \eqref{eq:rates}. Section~\ref{sec:stable} proved the other two.
\end{proof}

\section{Critical stability with an unknown transverse action}
\label{sec:twist}

The aligned proof used an exactly parabolic ideal product. A small
transverse rotation may destroy that property. We work instead with
a sequence of products whose lengths depend on both the radial
deviation and the unknown angle. The choice between two orders of
multiplication will control the sign of the angular contribution.

In $\Orth(2)$ let $\alpha(O)$ be the least absolute angle of $OD^{-1}$
over transverse signed permutations $D$ of the same determinant.
Thus $0\le\alpha(O)\le\pi/4$. It is unchanged by transposition or
by signed coordinate permutations on either side.

\begin{samepage}
\begin{prop}[Forward products suffice]\label{prop:twist}
In dimension three at $c=2$, there exist constants $C,e_0>0$
independent of the body $K$ and of $O\in\Orth(2)$ with the following
property. If $0\le e\le e_0$ and the members of $\HH_3$ and the matrix
$A=B_1(\eta)(I_L\oplus O)$ admit positive approximations of operator
error at most $e$, then
\begin{equation}\label{eq:transition}
 \Delta(K)\sqrt{\max\{\Delta(K),\alpha(O)\}}\le C e .
\end{equation}
No approximate inverse of $A$ is required.
\end{prop}
\end{samepage}
\begin{proof}
If the assertion fails, take $C=j$ and $e_0=1/j$ and choose
a violating triple $(K_j,O_j,e_j)$ for each positive integer $j$.
Suppressing the indices, we have
\[
 \delta=\Delta(K)>0,\qquad \rho=\sqrt{\max\{\delta,\alpha(O)\}},
 \qquad e=o(\delta\rho).
\]
Use the cone or its
dual attaining $M$, transposing the individual approximants in the
dual case. Transposition replaces $O$ by $O\trans$ and permutes
the control alphabet. Each bounded-length ideal word has an
$O(e)$-accurate positive approximation, uniformly in the twists.
This includes conjugates pointing in either direction on every axis.

\st{An extremal ray}
Take $(1,Mn)$ with $|n|=1$ in this cone and set $m=\max|n_i|$.
By \eqref{eq:strong},
\[
 \sqrt3\,\delta\left(m-\frac1{\sqrt3 M}\right)\le O(e).
\]
Thus $\delta^2=O(e)$, so $\delta\to0$. Moreover
$m-1/\sqrt3=O(e/\delta)=o(\rho)$. The other absolute coordinates
differ from $1/\sqrt3$ by $o(\rho)$ as well, by summing their squares.
Choose coordinate signs making all $n_i$ positive. This basis change
normalizes the controls. If it changes the sign of the boost, conjugate
the resulting letter by a diagonal control reversing $e_1$ to recover
a forward boost. All these changes preserve $\alpha(O)$.

Write $z=\sqrt3 x$, $\one=(1,1,1)$, and
$\mathcal Q(t,z)=|z|^2/3-t^2$. The initial vector is
\[
 w=(1-\delta,\sqrt3 n),\qquad
 \mathcal Q(w)=2\delta-\delta^2,\qquad \sqrt3 n=\one+o(\rho).
\]
After any fixed number of positive approximating letters,
$\mathcal Q=2\delta-\delta^2+O(e)$ since intermediate norms are bounded.
Positivity gives $\mathcal Q\le(M^2-1)t^2$ and $t\ge0$.
As $\rho$ is bounded, $e=o(\delta)$. Since $M^2-1\sim2\delta$, the output time must be at least $1-o(1)$.

\st{The limiting twist}
Pass to a subsequence $O\to O_0$. Precompose $A$ by the control that
reverses $e_1$ and one transverse axis. On the limiting input
$(1,\one)$ the output time and first scaled spatial coordinate equal
one, and the transverse pair is $O_0(1,-1)$ up to sign. If either
entry had absolute value greater than one, an opposing boost on that
axis would reduce the time strictly below one. The pair has length
$\sqrt2$, so it is a corner of the square. An orthogonal plane map
sending one corner to a corner is a signed permutation. Thus
$\alpha(O)\to0$, and only now do we conclude $\rho\to0$.

For $\det O_0=1$ let $\Pi_i$ swap the other two spatial coordinates.
For $\det O_0=-1$ put $\Pi_i=I$. The signed permutation reversing
$e_1$ with transverse block $O_0^{-1}\Pi_1|_{e_1^\perp}$ is proper.
Precompose by it and conjugate cyclically to form three ideal words
\[
 U_i=G_i(\theta)P_i\Pi_i,\qquad \theta\longrightarrow0 .
\]
The same signed angle works for all three since $OO_0^{-1}$ is a
rotation near the identity. Eventually $|\theta|=\alpha(O)$, as
the limiting signed permutation is isolated. Only the whole words need to have
positive approximations.

\st{Scaling the light ray}
Use coordinates
\[
 t=p+q,\quad z=(p-q)\one+Y,\quad Y\cdot\one=0,\quad
 \mathcal Q=|Y|^2/3-4pq .
\]
With $\rho=\sqrt{\max(\delta,|\theta|)}$ define
$D_\rho(p,Y,q)=(p,Y/\rho,q/\rho^2)$.
Pass to limits $\lambda=\lim\delta/\rho^2$ and
$\kappa=\lim\theta/\rho^2$, with $\max(\lambda,|\kappa|)=1$.
Since $Y=o(\rho)$ and $p\to1$, the identity
$4p q/\rho^2=|Y|^2/(3\rho^2)-(2\delta-\delta^2)/\rho^2$ gives
\[
 D_\rho w\longrightarrow w_*=(1,0,-\lambda/2).
\]
Define $b_i=e_i-\one/3$, $v_i=e_i\times\one$,
$R_i=I-3b_i b_i\trans$ on the plane of $Y$, and define
\[
 X(b,v)(p,Y,q)=(b\cdot Y,\ 6bq+vp,\ v\cdot Y/6).
\]
Substitution gives $P_i(p,Y,q)=(p-Y_i+2q,R_iY+6b_iq,q)$.
The derivative of $G_i$ is $z\mapsto e_i\times z$ in the spatial
coordinates. It sends the $p$ input to $v_i p$ in the plane and
$Y$ to $v_i\cdot Y/6$ in the $q$ coordinate. Its $p$-to-$q$ entry
vanishes. Consequently
\begin{equation}\label{eq:scaled}
 D_\rho U_i D_\rho^{-1}
  =\big(I+\rho X(b_i,\kappa v_i)+o(\rho)\big)\widehat T_i ,
 \qquad \widehat T_i=\diag(1,T_i,1),
\end{equation}
where $T_i=R_i\Pi_i$ on the plane. Here $T_i b_i=-b_i$.
The matrix $T_i$ is $-I$ for $\det O_0=1$ and $R_i$ otherwise.
The angular remainder after scaling is $O(\theta^2/\rho^2)=O(\rho^2)$.
The positive word approximations also satisfy \eqref{eq:scaled}
because $O(e/\rho^2)=o(\delta/\rho)=o(\rho)$, using
$\delta\le\rho^2$.

\st{Long products}
For fixed $L_0$ and at most $L_0/\rho$ such approximate words,
every scaled prefix has bounded norm since each scaled factor has
norm $1+O(\rho)$. The inverse scaling has bounded norm, so unscaled
prefix vectors are bounded as well. In the original coordinates the
drift of $\mathcal Q$ at each step is $O_{L_0}(e)$. Its total drift is
$O_{L_0}(e/\rho)=o(\delta)$, even if $|\theta|/\delta$ diverges.
Positivity again implies $t\ge1-o(1)$. As the unscaled $q$ is
$O_{L_0}(\rho^2)$, every limiting scaled product of this kind sends
$w_*$ to a vector with $p\ge1$.

\st{Two orders of multiplication}
Write $U_{ij}=U_iU_j$, and likewise for longer products in ordinary
matrix order. Choose a word $W$ and its cyclic relabeling $W'$ from
the following table.
\[
\begin{array}{ccccc}
\toprule
 \det O_0 & W & W' & b & v\\
\midrule
 +1& U_{13}&U_{21}&b_1-b_3&v_1-v_3\\
 -1& U_{1213}&U_{2321}&-3b_3&v_3\\
\bottomrule
\end{array}
\]
The scaled approximations of $W,W'$ have constant term $I$ and
linear coefficients $X_1=X(b,\kappa v)$ and $X_2=X(b',\kappa v')$,
where primes mean cyclic relabeling. Indeed conjugation by
$\widehat T_i$ acts on both arguments of $X$ by $T_i$. In the second
row $R_1R_2R_1=R_3$, and the sums for $b,v$ are respectively
$b_1-b_3+b_2-b_3$ and $v_1+v_3+v_2+v_3$.
In both rows
\[
 b\cdot v=b'\cdot v'=0,\quad b\cdot v'=-b'\cdot v=3\det O_0,\quad
 |b+b'|^2=\begin{cases}2&(\det O_0=1),\\6&(\det O_0=-1).\end{cases}
\]
Raising each scaled approximation to the power $\lfloor a/\rho\rfloor$
for fixed $a>0$ gives the limit $\exp(aX_j)$ by \eqref{eq:scaled}.
Both orders of the two powers obey the preceding length bound with
$L_0=8a+1$. Direct expansion gives
\[
 p(e^{aX_1}e^{aX_2}w_*)=
 1+a^2\left(-\tfrac32\lambda|b+b'|^2+\kappa b\cdot v'\right)+O(a^3).
\]
Reversing the order changes the sign of the last quadratic term.
Choose the order for which it is nonpositive. The full coefficient
is then at most $-3$, because $\max(\lambda,|\kappa|)=1$.
For small fixed $a>0$ the limit has $p<1$, a contradiction.
\end{proof}

\begin{remark}
The bound gives $\Delta=O(e^{2/3})$ uniformly, and
$\Delta=O(e/\sqrt{\alpha(O)})$ if $\alpha(O)>0$. For fixed positive
angular separation the linear order is sharp. In the body $K_z$ of
Section~\ref{sec:stable}, precede the chosen twisted boost by the
same transverse contraction. It sends $K_z$ into the ball before
the boost and twist. The matrix cost is still $1-b_z$, and the inverse
ideal matrix admits the same construction. No matching lower estimate
for every joint scaling of $e$ and $\alpha(O)$ is asserted.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Proposition~\ref{prop:partial} in Appendix~\ref{sec:partial} gives
an ideal forward matrix with error $O_{d,r}(\eps)$.
For $u<1/\sqrt d$ use the conjugated forward matrices in
Proposition~\ref{prop:bound}. At the two critical parameters apply
Proposition~\ref{prop:cuspupper} in dimension two, where the
transverse action is a sign, and Proposition~\ref{prop:twist}
in dimension three.

For the lower bounds take exact controls. Use opposite damped boosts
as the rescaled $F,G$. In Section~\ref{sec:stable} they have zero
axial error and recovery error $1-b_z^2=\Theta(z)$, so choose the
deformation parameter there proportional to $\eps$.
In Proposition~\ref{prop:cusplower} put $\rho=\eps/2$ and
$\xi=(\eps/(2C_d))^{2/3}$. The axial error vanishes, the recovery
error is $2\rho-\rho^2\le\eps$, and the deviation is $\xi/(1+\xi)$.
\end{proof}

\section{Operational consequences and limits}
\label{sec:oper}

\subsection{A binary test and a correlation bound}
On the unit ball a binary affine test distinguishing the two states
$\pm n$ with certainty must have positive-outcome probability
\[
 p(+_n\mid x)=\frac{1+n\cdot x}{2}.
\]
Indeed the two endpoint values fix the offset and force saturation of
Cauchy--Schwarz for the linear part. For unit $x$ this is
$\cos^2(\theta/2)$, where $\theta$ is the angle between $n$ and $x$.
This statement applies to each test that is available. An identification
of all composite states and effects would require additional postulates.

For related links between local geometry and correlations see
\cite{janotta,stevens}. Our bound needs only one calibrated system. Consider a bipartite
experiment with two binary settings on each side and outcomes in
$\{-1,1\}$. Suppose each setting on the remote side induces an ensemble
of local states in $K$, with the same average state for both settings.
Local binary tests act affinely on these conditional states. Write
$S=\langle A_0 B_0\rangle+\langle A_0 B_1\rangle+
\langle A_1 B_0\rangle-\langle A_1 B_1\rangle$.

\begin{corollary}\label{cor:chsh}
If $m\B\subseteq K\subseteq R\B$, then
$|S|\le\min\{4,2\sqrt2\,R/m\}$.
\end{corollary}
\begin{proof}
A local expectation $b+v\cdot x$ obeys $|b|+m|v|\le1$.
After division by $R/m$ it is bounded in modulus by one throughout
$R\B$. There it is a convex mixture of constant signs and centered
linear functions of norm at most $1/R$. For two centered functions,
let $z_j$ be the mean of the local conditional states weighted by the
remote sign for setting $j$. Then $|z_j|\le R$, giving the bound
\[
 (|z_0+z_1|+|z_0-z_1|)/R\le2\sqrt2.
\]
If the first function is the constant $+1$ and the other is $X$, the
absolute contributions for the two remote settings are at most
$1+\mathbb E X$ and $1-\mathbb E X$. The ensemble means agree, so the
sum is at most two. The other constant cases follow by relabeling.
Convexity and rescaling give the result.
\end{proof}

For example, in dimension three with $r=4$ and $\eps=10^{-3}$,
the positive root in \eqref{eq:quad} lies between $0.0054239$ and
$0.0054240$. This follows by substituting the endpoints into
$\Delta(\sqrt3-1+\Delta)=4\eps$. Hence
\[
 0.994576\,\B\subseteq K\subseteq1.005454\,\B,
 \qquad |S|<2.860 .
\]
This is a model-dependent implication of a bound on an entire rescaled
matrix. The tolerance is not the uncertainty in one measured frequency.
For comparison, Mazurek et al.\ \cite{mazurek} constrain operational
state spaces and correlations using experimental tomography.

\subsection{Four preparations and a spectral distance}
\label{sec:wire}

Fix a field and four sites. For this subsection $F$ denotes a single
tensor spectral point on the four sites in the sense of \cite{euclid}.
Write $d_F(i,j)=\log_2 F(\mathrm{wire}_{ij}(2))$ for the distance
of a shared binary label. We use two results of that preprint.
By its subset normalization, Corollary 3.4, Theorem 4.3 and (4.5),
the sum of the squares on the diagonals is at most the sum of the
squares on the four sides, in any cyclic order. By Theorem 1.1
Euclidean distances on these sites are realizable up to a common
positive factor. This application is conditional on those external
results. We use neither statement in Theorems~A--D.

For a centrally symmetric $K$ let $N$ denote its gauge norm.
Given a quadruple of distinct points, measure error by requiring
\begin{equation}\label{eq:approxwire}
 (1-\omega)\sigma N(v-w)\le d_F(v,w)\le(1+\omega)\sigma N(v-w)
\end{equation}
for all six pairs, with one $F$, one $\sigma>0$, and $0\le\omega<1$.
The minimum below is over such common-scale realizations.

\begin{lemma}\label{lem:four}
Take orthogonal nonzero $x,y$ with $N(x)=|x|$, $N(y)=|y|$ and
$N(x\pm y)=|x\pm y|/Q$ for $Q\ge1$.
On $x,y,-x,-y$ the minimum error is $(Q-1)/(Q+1)$.
\end{lemma}
\begin{proof}
The squared norm lengths sum to $4(|x|^2+|y|^2)$ on the diagonals
and $4(|x|^2+|y|^2)/Q^2$ on the sides. The spectral inequality gives
$Q(1-\omega)\le1+\omega$. Conversely take $d_F(v,w)=\lambda|v-w|$
and $\sigma=\lambda(1+Q)/2$ to attain equality.
\end{proof}

\begin{corollary}[An exact four-point obstruction]\label{cor:wire}
At each aligned parameter with $\Mmax>1$, a compatible centrally
symmetric body admits four preparations for which the minimum error is
\[
 \frac{Q-1}{Q+1},\qquad k=\lfloor u^{-2}\rfloor+1,\qquad Q=\sqrt k\,u .
\]
\end{corollary}
\begin{proof}
Use $K=\operatorname{conv}(\B\cup K_+)$, preserved projectively by
the same boosts and signed permutations. Take
$x=ue_1$ and $y=u\sum_{i=2}^k e_i$.
Since $2\le k\le d$ and $\sqrt{k-1}\,u\le1$, both belong to $\B$.
Projection onto any $j$ axes commutes with boosts in those axes,
in the sense that it intertwines the homogeneous matrices. Thus the
outer-radius argument of Lemma~\ref{lem:one} bounds the projected
radius by $\max(1,\sqrt j\,u)$, using the cube when $j=1$.
This gives $N(x)=|x|$ and $N(y)=|y|$. Sign averages of the orbit
point $p$ give $x\pm y\in K$. They attain the projected radius $Q>1$
on the first $k$ coordinates, so $N(x\pm y)=1$. Apply
Lemma~\ref{lem:four}.
\end{proof}

At $r_7$ in dimension three the minimum is approximately $0.035388$.
It concerns this body and these four preparations. The ball is also
compatible and has zero error.

\begin{corollary}[Transfer of the critical rate]\label{cor:transfer}
At the two critical parameters, restrict either error model to
centrally symmetric bodies. For the fixed preparations
\[
 x=\frac{e_1}{d-1},\qquad y=\frac{\sum_{i=2}^d e_i}{d-1},\qquad -x,\ -y ,
\]
the supremum of the optimal error has order $\Theta(\eps^{2/3})$.
\end{corollary}
\begin{proof}
These points lie in the convex hull of the frame. Since
$M^{-1}\le|v|/N(v)\le M$ for nonzero $v$, the Euclidean realization
with the midpoint scale gives $\omega\le(M^2-1)/(M^2+1)$.
Apply Theorems~\ref{thm:C} and~\ref{thm:D}.
For $K_\xi$ from Proposition~\ref{prop:cusplower}, deleting any one
coordinate projects every added point into the unit ball. Indeed
the squared projected length is at most
$(1+\xi/t^2)^2(1-1/(dt^2))\le1$ by odd parity and
$2\xi+\xi^2\le1/d$. Thus $x,y$ have Euclidean norms also in the gauge.
The two diagonal directions $x\pm y$ have radial extent exactly
$1+\xi$, by the initial orbit and sign symmetry. Lemma~\ref{lem:four}
gives $\xi/(2+\xi)$, with $\xi$ of order $\eps^{2/3}$ in both models.
\end{proof}

\subsection{Scope and open questions}
A symmetry of a cone, a limit of rescaled products and a deterministic
gate are distinct. If every specified branch acts locally on a
composite by tensoring with the identity, its rescaled matrix limits
also preserve the closed composite cone. This by itself does not
select a dimension or characterize multipartite states. No assumption
identifies physical branches with tensor summands.

For general transverse actions, the three-dimensional distance problem
beyond $\operatorname{arcosh}2$ remains open in this analysis.
Even a discrete example need not admit a nonball. A second question
is whether one can obtain a useful explicit prefactor in
Proposition~\ref{prop:twist}. The error budgets considered here are
deterministic bounds on linear maps in an exact preparation frame.
Statistical estimation and uncertainty in that frame require
additional analysis.

\appendix
\section{From a recovery test to a matrix bound}
\label{sec:partial}

\begin{prop}\label{prop:partial}
Under \eqref{eq:pr} with the indicated control approximations, put
$B=B_1(\eta)$ and $\alpha=f+z+\tau$. For fixed $d,r$, as $\alpha\to0$,
\begin{equation}\label{eq:partial}
 \inf_{O\in\Orth(d-1)}\|F-B(I_L\oplus O)\|=O_{d,r}(\alpha)
\end{equation}
uniformly over compatible bodies.
\end{prop}

\begin{proof}
All constants below depend only on $d,r$. We first obtain a rough
uniform bound on $K$, since \eqref{eq:cube} was proved using exact
data. Write $\ell F=(c',w\trans)$. Positivity on the frame implies
$|w_i|\le c'$ and calibration gives $c'=c+O(f)$, $w_1=s+O(f)$.
Thus $\|\ell F\|$ is uniformly bounded. Positivity of $F\widetilde H$
on $(1,x)$ gives for each ideal control $H$
\[
 \ell FH(1,x)\ge -C_0\tau\sqrt{1+|x|^2}.
\]
Send either sign of axis $i$ to $e_1$ and average over the stabilizer
of $e_1$ on the left. The transverse terms vanish, giving
$|w_1 x_i|\le c'+C_0\tau\sqrt{1+|x|^2}$. Taking the largest
coordinate, using $w_1\ge s/2>0$ and absorbing the small term proves
$|x|\le C_1$.

Let $N=d+1$ and use the norm $\|\cdot\|_\mu$ with unit ball
$\orderint$ of Lemma~\ref{lem:normal}. This interval contains the
coordinate cross-polytope by the marked frame and is uniformly bounded
by the preceding estimate on $K$. Thus its norm and the induced
operator norm are uniformly equivalent to Euclidean norms.
For a positive $T$, $\|T\|_\mu=\|T\mu\|_\mu$ since
$-\mu\le v\le\mu$ implies $-T\mu\le Tv\le T\mu$ in the cone order.

Set $e=\|(F-B)\mu\|_\mu=O(f)$ and $g=\|GF-I\|_\mu=O(z)$.
The points $p_1^\pm$ give
$h^{-1}\mu\le B\mu\le h\mu$. Consequently
\[
 (h^{-1}-e)\mu\le F\mu\le(h+e)\mu,\qquad
 \|F\|_\mu\le h+e,\qquad \|G\|_\mu\le\frac{1+g}{h^{-1}-e}.
\]
The last bound follows from positivity of $G$ and $GF\mu\le(1+g)\mu$.
For $e<1/(2h)$ and $g<1/2$ all these maps are uniformly bounded and
$F^{-1}=(GF)^{-1}G=G+O(z)$. Evaluating $F$ on $B^{-1}L=L$ yields
\begin{equation}\label{eq:apinv}
 F^{-1}|_L=B^{-1}|_L+O(f),\qquad
 G|_L=B^{-1}|_L+O(f+z).
\end{equation}

For $H$ in the stabilizer of $e_1$ put $W=FHF^{-1}$.
Then $W\mu=\mu+O(f)$ and $W$ differs from the positive
$F\widetilde H G$ by $O(z+\tau)$. The norm identity implies
$\|W\|_\mu\le1+O(\alpha)$, and likewise for $W^{-1}$ by using
the separate approximation to $H^{-1}$. The same argument applied
directly to the controls gives $\|H^{\pm1}\|_\mu\le1+O(\tau)$
for every ideal $H\in\HH_d$.

For $T=W$ or any ideal control there is a $b=1+O(\alpha)\ge1$
such that $b^{-1}\orderint\subseteq T\orderint\subseteq b\orderint$.
Since $|\det T|=1$, integration yields
\[
 b^{-(N+2)}\Sigma\ \preceq\ T\Sigma T\trans
                  \ \preceq\ b^{N+2}\Sigma
\]
in the order of quadratic forms. Both $\Sigma$ and its inverse are
uniformly bounded by comparison with the two bounding balls.
Inverting and conjugating gives
$T\trans\Sigma^{-1}T=\Sigma^{-1}+O(\alpha)$.
Average $\Sigma^{-1}$ over the ideal controls. This changes it by
$O(\alpha)$ and gives a positive multiple of
$M_0=\diag(b_0,I_d)$, with the multiple and $b_0$ bounded above
and away from zero by the uniform bounds. Hence
$W\trans M_0W=M_0+O(\alpha)$ and
\[
 H\trans F\trans M_0FH=F\trans M_0F+O(\alpha).
\]

Replace the columns of $F$ on $L$ by the corresponding columns of $B$,
obtaining $F_0=\left(\begin{smallmatrix}B|_L&P\\0&V_0\end{smallmatrix}\right)$
with $\|F-F_0\|\le f$. Average the last identity over $H$, replacing
$F$ by $F_0$ at a cost $O(f)$. The averaged form has zero off-diagonal
block and scalar transverse block. For $M_L=M_0|_L$ this gives
\[
 (B|_L)\trans M_L P=O(\alpha),\qquad
 P\trans M_L P+V_0\trans V_0=\lambda I+O(\alpha).
\]
It follows that $P=O(\alpha)$ and $V_0\trans V_0=\lambda I+O(\alpha)$.

Finally let $R$ be the diagonal control reversing the first axis.
The matrices $(RF)^2,(RG)^2$ fix $\mu$ to within $O(f+z)$
by \eqref{eq:apinv} and uniform boundedness. Each differs by $O(\tau)$
from a positive matrix obtained by replacing $R$ by $\widetilde R$.
Their order norms are therefore at most $1+O(\alpha)$.
By volume comparison the same upper bound holds for their absolute
determinants. Since $|\det(GF)|\ge(1-z)^N$, we get
$|\det F|=1+O(\alpha)$. Column replacement changes the determinant
by $O(f)$ on this bounded set. Since $\det(B|_L)=1$, we have
$|\det V_0|=1+O(\alpha)$, hence $\lambda^{d-1}=1+O(\alpha)$.
The averaged transverse form has $\lambda\ge0$, so polar decomposition
gives \eqref{eq:partial}.
\end{proof}

\section{Integer certificate for the octahedral gap}
\label{sec:certificate}

We give the complete finite check used in Proposition~\ref{prop:gap}.
There is no search over words or floating-point decision in the
certificate. On the closed rectangle
\[
 \mathcal R=[1709/1000,2]\times[0,415/1000]\quad\text{in }(c,q)
\]
we certify $1<(Wo)_0<c$ for some listed word at every point except
$(2,0)$.

\st{Polynomial recurrence}
In this appendix alone read strings in order of application from
left to right. The lowercase letters $x,y,z$ act by
$B_i(\eta)G_i(\theta)$ for $i=1,2,3$ and capitals act by their inverses.
Start at $(t,u_1,u_2,u_3)=(1,0,0,0)$, with spatial coordinates divided
by $\sinh\eta$. For sign $\sigma=1$ or $-1$ and cyclic indices $(i,j,k)$,
use the simultaneous recurrence
\[
\begin{aligned}
 t'&=ct+\sigma(c^2-1)u_i, & u_i'&=\sigma t+cu_i,\\
 u_j'&=C u_j-\sigma S u_k, & u_k'&=C u_k+\sigma S u_j,
\end{aligned}
\qquad C=\frac{1-q^2}{1+q^2},\quad S=\frac{2q}{1+q^2}.
\]
For a word of length $n$ ending at time $t$, form
\[
 P=(1+q^2)^n(t-1),\qquad Q=(1+q^2)^n(c-t).
\]
These are integer polynomials of bidegree at most $(n,2n)$.
In fact the time degree in $c$ is at most $n$ and each spatial degree
at most $n-1$ by induction.

\st{One boundary convention}
When a rectangle meets $q=0$ and the word is \texttt{xyXYxy}, replace
$P$ in the coefficient test by $(P(c,q)-P(c,0))/q^2$.
The recurrence gives an even polynomial in $q$ for this word with
\[
 P(c,0)=c^2(c-2)^2(c^2-1).
\]
Positivity of the replacement proves $P>0$ for $q>0$ and the displayed
factorization gives it also at $q=0$ unless $c=2$.

\st{Testing a closed cell}
For each of the two test polynomials $L$ and a rectangle
$[a,b]\times[u,v]$, check that \emph{every} coefficient, including
all boundary indices $0\le i\le n$, $0\le j\le2n$, of
\begin{equation}\label{eq:bern}
 (1+X)^n(1+Y)^{2n}
 L\left(\frac{a+bX}{1+X},\frac{u+vY}{1+Y}\right)
\end{equation}
is strictly positive. This suffices on the entire rectangle by taking
$X,Y\ge0$ and using the leading rows and columns for infinite
endpoints. Cell boundaries have denominator dividing $64000$, so
multiplying by $64000^{3n}$ allows ordinary integer arithmetic.

\st{Complete subdivision rule}
Start at $\mathcal R$ at depth zero. Try these words in order, stopping
at the first passing both tests. If none works, bisect both intervals
and apply the rule to all four closed children. Failure at depth six
would invalidate the certificate.
\[
\begin{array}{c|rrrrrr}
\toprule
\text{word}&\texttt{xyXzxyXYxz}&\texttt{xyXYxyzYZx}&\texttt{xyzYxy}&
\texttt{xyXYxy}&\texttt{xyXzxyXY}&\texttt{xyXYxyzYZ}\\
\text{leaves}&16&15&12&10&7&7\\
\midrule
\text{word}&\texttt{xyXYzyX}&\texttt{xyzYxyz}&\texttt{xyXzxZXz}&
\texttt{xyXYzyZ}&\texttt{xyXzxyX}&\\
\text{leaves}&3&3&3&1&2&\\
\bottomrule
\end{array}
\]
The leaf counts by depth $0$ through $6$ are $(0,0,4,41,27,3,4)$.
All $79$ leaves pass, with $26\,206$ strictly positive coefficients
in total. To reproduce the check, one may expand each monomial in
\eqref{eq:bern} using the two binomial products
$(a+bX)^i(1+X)^{n-i}$ and $(u+vY)^j(1+Y)^{2n-j}$.
A second check used spatial variables multiplied by $\sinh\eta$ and
integer interpolation at $X=1,\ldots,n+1$ and $Y=1,\ldots,2n+1$.
\st{Reproducibility}
The two verification scripts are not included in this
preprint. They use Python 3.8 or later and only the standard library.
In the verification package, run
\begin{center}
\begin{tabular}{@{}l@{}}
\texttt{python3 anc/check\_octahedral.py}\\
\texttt{python3 anc/check\_algebra.py}
\end{tabular}
\end{center}
The first script implements the subdivision and coefficient test.
The second uses the same cells and words, recomputes the coefficients
by interpolation, and checks the algebra in Sections~\ref{sec:distance}
and~\ref{sec:twist}. It also tests a finite subset of the spike images
of Proposition~\ref{prop:cusplower} by exact integer inequalities.
The proof for the full orbit is in Section~\ref{sec:cusp}.

\section*{Use of generative AI}
The author chose the research question and directed the investigation.
Gemini was used for exploratory discussion and manuscript review.
OpenAI ChatGPT and Codex contributed substantially to the formulation
of conjectures, development and revision of proofs, literature searches,
computational checks and drafting of the English text. The author is
responsible for the entire manuscript, including its proofs, references
and verification code.


\clearpage
\begin{thebibliography}{99}
\small
\setlength{\itemsep}{1.5pt}
\raggedright
\bibitem{gm}
F.~W.~Gehring and G.~J.~Martin.
\href{https://annals.math.princeton.edu/2009/170-1/p04}{Minimal
co-volume hyperbolic lattices, I: The spherical points of a Kleinian group}.
\emph{Ann. of Math.} \textbf{170}, 123--161 (2009).

\bibitem{wilce}
A.~Wilce.
\doi{10.22331/q-2019-07-08-158}{Conjugates, filters and quantum mechanics}.
\emph{Quantum} \textbf{3}, 158 (2019).

\bibitem{barnum}
H.~Barnum, C.~Ududec and J.~van de Wetering.
\href{https://arxiv.org/abs/2306.00362}{Self-duality and Jordan structure
of quantum theory follow from homogeneity and pure transitivity}.
arXiv:2306.00362 (2023).

\bibitem{vdd}
F.~Verstraete, J.~Dehaene and B.~De Moor.
\doi{10.1103/PhysRevA.64.010101}{Local filtering operations on two qubits}.
\emph{Phys. Rev. A} \textbf{64}, 010101(R) (2001).

\bibitem{karamchedu}
C.~Karamchedu, M.~Fox and D.~Gottesman.
\href{https://arxiv.org/abs/2411.02369}{A criterion for post-selected
quantum advantage}. arXiv:2411.02369 (2024).

\bibitem{km}
M.~Krumm and M.~P. M\"uller.
\doi{10.1038/s41534-018-0123-x}{Quantum computation is the unique reversible circuit model for which bits are balls}.
\emph{npj Quantum Inf.} \textbf{5}, 7 (2019).

\bibitem{dl}
G.~de la Torre, L.~Masanes, A.~J. Short and M.~P. M\"uller.
\doi{10.1103/PhysRevLett.109.090403}{Deriving quantum theory from its local structure and reversibility}.
\emph{Phys. Rev. Lett.} \textbf{109}, 090403 (2012).

\bibitem{chen}
S.-S.~Chen and L.~Greenberg.
\doi{10.1016/B978-0-12-044850-0.50013-7}{Hyperbolic spaces}.
In \emph{Contributions to Analysis}, Academic Press, 49--87 (1974).

\bibitem{knapp}
A.~W.~Knapp.
\href{https://www.math.stonybrook.edu/~aknapp/pdf-files/mich-jour-1968.pdf\#page=8}{Doubly generated Fuchsian groups}.
\emph{Michigan Math. J.} \textbf{15}, 289--304 (1968).

\bibitem{fu}
X.~Fu.
\doi{10.1016/j.jalgebra.2012.05.013}{The dominance hierarchy in root systems of Coxeter groups}.
\emph{J. Algebra} \textbf{366}, 187--204 (2012).
\href{https://arxiv.org/abs/1108.2940}{arXiv:1108.2940}.

\bibitem{hofmann}
G.~Hofmann and K.-H.~Neeb.
\href{https://arxiv.org/abs/1204.2095}{On convex hulls of orbits of
Coxeter groups and Weyl groups}. arXiv:1204.2095 (2012).

\bibitem{marquis}
L.~Marquis.
\doi{10.4171/GGD/416}{Coxeter group in Hilbert geometry}.
\emph{Groups Geom. Dyn.} \textbf{11}, 819--877 (2017).

\bibitem{dg}
J.~Danciger, F.~Gu\'eritaud, F.~Kassel, G.-S.~Lee and L.~Marquis.
\doi{10.4171/JEMS/1539}{Convex cocompactness for Coxeter groups}.
\emph{J. Eur. Math. Soc.} \textbf{27}(1), 119--181 (2025).

\bibitem{mejstrik}
T.~Mejstrik and V.~Yu.~Protasov.
\href{https://arxiv.org/abs/2505.01229}{Constructive solution of the
common invariant cone problem}. arXiv:2505.01229 (2025).

\bibitem{epperlein}
J.~Epperlein and F.~Wirth.
\href{https://arxiv.org/abs/2311.18633}{The joint spectral radius is
pointwise H\"older continuous}. arXiv:2311.18633 (2023).

\bibitem{passer}
B.~Passer.
\href{https://arxiv.org/abs/1305.3546}{An approximate version of the
Jordan von Neumann theorem for finite dimensional real normed spaces}.
arXiv:1305.3546 (2013).

\bibitem{atg}
OpenAI.
\href{https://github.com/openai/math/blob/main/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}
{\emph{Arithmetic tensor geometry}}.
OpenAI Math Release preprint, 11 December 2026 edition.

\bibitem{euclid}
OpenAI.
\href{https://github.com/openai/math/blob/main/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}
{\emph{Euclidean geometry in the asymptotic spectrum of tensors}}.
OpenAI Math Release preprint, 24 November 2026 edition.

\bibitem{mueller}
M.~P. M\"uller.
\doi{10.21468/SciPostPhysLectNotes.28}{Probabilistic theories and reconstructions of quantum theory}.
\emph{SciPost Phys. Lect. Notes} \textbf{28} (2021).

\bibitem{felikson}
A.~Felikson.
\doi{10.1006/eujc.1998.0238}{Coxeter decompositions of hyperbolic polygons}.
\emph{Eur. J. Combin.} \textbf{19}, 801--817 (1998).

\bibitem{janotta}
P.~Janotta, C.~Gogolin, J.~Barrett and N.~Brunner.
\href{https://arxiv.org/abs/1012.1215}{Limits on non-local correlations
from the structure of the local state space}. arXiv:1012.1215 (2010).

\bibitem{stevens}
N.~Stevens and P.~Busch.
\doi{10.1103/PhysRevA.89.022123}{Steering, incompatibility, and Bell-inequality
violations in a class of probabilistic theories}.
\emph{Phys. Rev. A} \textbf{89}, 022123 (2014).

\bibitem{mazurek}
M.~D. Mazurek, M.~F. Pusey, K.~J. Resch and R.~W. Spekkens.
\doi{10.1103/PRXQuantum.2.020302}{Experimentally bounding deviations from quantum theory in the landscape of generalized probabilistic theories}.
\emph{PRX Quantum} \textbf{2}, 020302 (2021).
\end{thebibliography}
\end{document}